\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Price of Maximum Nash Welfare under Item Caps},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\MNW}{\mathcal{N}}
\newcommand{\pos}[1]{\bigl(#1\bigr)_{+}}

\title{The Price of Maximum Nash Welfare under Item Caps}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
How much total utility can be lost by maximizing the Nash product when
each good accounts for only a small fraction of any agent's value?
We study additive valuations over indivisible goods, normalized to one
per agent, and assume a positive Nash product is attainable.
If each singleton value is at most \(c/\sqrt n\) for fixed \(c>0\),
the worst ratio of optimal total utility to total utility at a Nash
maximizer is asymptotic to
\(\sqrt n\max_{b\in\mathbb Z_{\ge 1}}bc/(1+b(b-1)c^2)\).
The maximizing integer changes at \(c=1/\sqrt{b(b+1)}\).
In matching examples, almost every agent receives that many equally
valued goods.
A bound on individual transfers and a simultaneous exchange of bundles
and goods yield the upper bound for any finite number of goods.
The limit is independent of how ties among Nash maximizers are resolved.
\end{abstract}

\noindent\textbf{Keywords}\quad Fair division, indivisible goods, Nash welfare,
utilitarian welfare, price of fairness

\smallskip
\noindent\textbf{JEL classification}\quad D61, D63, C78

\section{Introduction}

A planner who assigns every good to an agent who values it most maximizes
total utility. Such an assignment can leave many agents with nothing.
Maximizing the Nash product gives every agent positive utility whenever
this is feasible. The cost in total utility can be especially high when
one good is indispensable to one agent and much more valuable to another.
How much of this cost persists when every good has small value relative
to the entire endowment?

There are two different measures of how small a good is. The planner
can bound its value as a share of the value an agent assigns to all
goods. The effect of a transfer on the Nash product depends on the
good's share of its owner's utility. Even a good of
vanishing value by the first measure can account for the agent's entire
utility by the second. More generally, if it accounts for a fraction
\(1/b\) of the owner's utility, a transfer leaves the owner with a
fraction \((b-1)/b\) of the original utility. For \(b>1\), the Nash
product increases only if the recipient's utility grows by a factor
greater than \(b/(b-1)\).

We show that this integer \(b\) determines the sharp welfare comparison.
Normalize each agent's value of all goods to one and cap the value of
each good at \(c/\sqrt n\), where \(n\) is the number of agents.
In the worst case, the ratio of optimal total utility to total utility
at a Nash optimum grows as \(\sqrt n\). Its leading coefficient equals
\(c\) for \(c\ge 1/\sqrt{2}\). As the cap tightens, the worst examples
successively use two, three, and then arbitrarily many equally valued
goods per agent for almost all agents. Each change in this integer
produces a distinct transition in the coefficient.

The scale of the cap has an economic interpretation. If one good per
agent is indispensable, assigning these goods to their highest valuers
can generate at most \(n\) times the cap in total utility. A second
source of loss persists even when goods are arbitrarily small. A group
of order \(\sqrt n\) agents can each specialize in a different set of
goods, while the other agents value all sets equally. Sharing the goods
with these other agents can reduce total utility from order \(\sqrt n\)
to a constant. The two quantities coincide in order when the cap is of
order \(1/\sqrt n\). Section~\ref{sec:scales} makes this comparison
precise for caps on either side of that scale.

\paragraph{Related literature.}
For additive valuations, maximizing Nash welfare yields Pareto
efficiency and envy-freeness up to one good \citep{caragiannis2019mnw}.
\citet{bei2021} compare the utilitarian optimum with both the best and
the worst total utility among Nash maximizers. They call the latter
ratio, maximized over instances, the strong price of maximum Nash
welfare. They prove that both prices grow linearly in the number of
agents and that every Nash maximizer has total utility at least one
under normalization. In their lower bound, an agent can value a
single good almost as much as the entire endowment. We study how the
price varies as one restricts this concentration of value.

For convex feasible utility sets, \citet{bertsimas2011} study the
efficiency loss from proportional fairness, and \citet{cao2023}
derive tight bounds for this criterion. With equal maximum utilities,
the corresponding ratio grows on the square-root scale. Convexity
permits comparisons along line segments between utility vectors.
Indivisible allocations may admit no such intermediate outcomes.
Small-item assumptions also arise in the work of
\citet{caragiannis2019efx}, who study the Nash welfare attainable
under envy-freeness up to any good when some goods can be left
unallocated. Their large-market condition bounds each singleton
value by a fraction of the agent's proportional share. Here the cap
can exceed that share by a factor of order \(\sqrt n\), and the
objective of comparison is total utility.

\paragraph{Approach.}
The proof first applies the single-good comparison used in analyses
of Nash welfare \citep{caragiannis2019mnw}. We use it to bound the
value of a good to its highest valuer after deducting a term proportional
to that agent's utility at the Nash optimum. Optimizing the resulting
bound over the shares in one bundle explains why equal shares and an
integer parameter enter the answer. Summing over bundles leaves a
second problem. Counting the entire utility of the highest valuers
toward the deducted terms would count the welfare floor of one twice.
We prove that the agents responsible for most of these terms can be
assigned a small weight while the weighted sum of utilities remains
at least one. The proof combines a path of bundle exchanges with
transfers from agents outside the path. It bounds the aggregate
fraction of utility lost by these agents, allowing arbitrarily many
goods to change hands.

\section{Model and result}\label{sec:model}

Let \(N=\{1,\ldots,n\}\) be the set of agents and \(M\) a finite set
of indivisible goods. Each agent \(i\) has a nonnegative additive
valuation \(v_i\), with \(v_i(g)\) denoting \(v_i(\{g\})\). For
\(c>0\), impose
\begin{equation}\label{eq:cap}
 v_i(M)=1,\qquad v_i(g)\le \delta=\frac{c}{\sqrt n}
 \quad (i\in N,\ g\in M).
\end{equation}
An allocation \(A=(A_i)_{i\in N}\) partitions \(M\) into possibly
empty bundles. Define total utility and the Nash product by
\[
 S(A)=\sum_{i\in N}v_i(A_i),\qquad
 \Pi(A)=\prod_{i\in N}v_i(A_i).
\]
Throughout, \(\max_A\Pi(A)>0\). Write \(\MNW\) for the set of
allocations maximizing \(\Pi\). These allocations also maximize the
geometric mean of utilities. We call them Nash maximizers.
Assigning each good to a highest valuer gives the utilitarian optimum
\[
 W=\max_A S(A)=\sum_{g\in M}\max_{i\in N}v_i(g).
\]
The strong price and its counterpart with welfare-maximizing
tie-breaking are, respectively,
\[
 P_n(c)=\sup\frac{W}{\min_{A\in\MNW} S(A)},\qquad
 P_n^{+}(c)=\sup\frac{W}{\max_{A\in\MNW} S(A)}.
\]
Both suprema range over all instances satisfying the preceding
conditions, with no restriction on the finite cardinality of \(M\).

For each positive integer \(b\), define
\[
 F_b(c)=\frac{bc}{1+b(b-1)c^2}.
\]

\begin{theorem}\label{thm:main}
For every fixed \(c>0\),
\begin{equation}\label{eq:limit}
 \lim_{n\to\infty}\frac{P_n(c)}{\sqrt n}
 =\lim_{n\to\infty}\frac{P_n^{+}(c)}{\sqrt n}
 =F(c):=\max_{b\in\mathbb Z_{\ge1}} F_b(c).
\end{equation}
Put \(c_0=+\infty\) and \(c_b=1/\sqrt{b(b+1)}\) for \(b\ge1\).
For \(c_b<c<c_{b-1}\), the unique maximizing index is \(b\).
At \(c=c_b\), exactly \(b\) and \(b+1\) maximize the expression.
\end{theorem}

For fixed \(c\), the maximum exists since \(F_b(c)\to0\) as
\(b\to\infty\). The transition claims follow from the identity
\[
 F_{b+1}(c)-F_b(c)=
 \frac{c\bigl(1-b(b+1)c^2\bigr)}
 {(1+b(b-1)c^2)(1+b(b+1)c^2)}.
\]
For example, at \(c=1/2\) the maximizing index is two and the
coefficient is \(2/3\), compared with \(1/2\) from a single
indispensable good. At a transition the tie concerns the indices in
\eqref{eq:limit}. It need not arise from two Nash maximizers of the
same instance.

We prove the upper bound for \(P_n(c)\) in Section~\ref{sec:upper}
and the lower bound for \(P_n^{+}(c)\) in Section~\ref{sec:lower}.
Since \(P_n^{+}(c)\le P_n(c)\), these bounds establish both limits.

\section{A uniform upper bound}\label{sec:upper}

Fix \(c>0\) and abbreviate \(F=F(c)\). Fix any \(A\in\MNW\), let
\(u_i=v_i(A_i)>0\), and write \(S=\sum_i u_i\). For each \(g\),
let \(j(g)\) be its owner in \(A\), choose a highest valuer \(i(g)\)
once and for all, and put
\[
 r_g=\frac{v_{j(g)}(g)}{u_{j(g)}},\qquad w_g=v_{i(g)}(g).
\]
Thus \(\sum_{g\in A_j} r_g=1\) for each \(j\), and \(\sum_g w_g=W\).
For \(E\subseteq M\), let
\[
 W_i(E)=\sum_{\substack{g\in E\\ i(g)=i}}w_g,\qquad
 W(E)=\sum_i W_i(E).
\]
Normalization implies \(W_i(E)\le1\).

\subsection{Single-good transfers and equal shares}

Moving \(g\) from \(j=j(g)\) to any \(i\ne j\) changes the Nash
product by a factor of \((1-r_g)(1+v_i(g)/u_i)\), which is at most
one. Together with \eqref{eq:cap}, this gives
\begin{equation}\label{eq:transfer}
 v_i(g)\le\min\left\{\frac{c}{\sqrt n},\frac{u_i r_g}{1-r_g}\right\}
 \qquad (i\in N,\ r_g<1).
\end{equation}
For the owner this follows from \(v_j(g)=u_jr_g\). A zero share
therefore implies that every agent values the good at zero. At
\(r_g=1\) only the cap will be used.

\begin{lemma}\label{lem:shares}
For every \(E\subseteq M\),
\begin{equation}\label{eq:weighted}
 W(E)\le F\sqrt n\left(1+\sum_i u_i W_i(E)\right).
\end{equation}
\end{lemma}

\begin{proof}
For a good with share \(r\), write \(x\) for the highest valuer's
utility in units of \(1/\sqrt n\). To bound its contribution after
subtracting the weighted term in \eqref{eq:weighted}, define
\[
 h(r)=\max_{x\ge0}\pos{1-Fx}
       \min\left\{c,\frac{xr}{1-r}\right\}
 \quad(0\le r<1),\qquad h(1)=c,
\]
where \(y_+=\max\{y,0\}\). Set \(a=Fc\) and
\(\rho=2a/(1+2a)\). Direct maximization yields
\begin{equation}\label{eq:h}
 h(r)=
 \begin{cases}
  \dfrac{r}{4F(1-r)},&0\le r\le\rho,\\[5pt]
  c(1+a-a/r),&\rho\le r\le1.
 \end{cases}
\end{equation}
Indeed, for \(0<r<1\) the cap binds at \(x=c(1-r)/r\).
Up to the smaller of this point and \(1/F\), the objective is a
quadratic with vertex \(1/(2F)\). Beyond the cap point the objective
is nonincreasing, and from \(1/F\) onward it vanishes. We may thus
choose the smaller of \(1/(2F)\) and \(c(1-r)/r\). The two choices
coincide at \(r=\rho\), and the endpoint values follow directly.

We claim that every finite list of nonnegative shares satisfies
\begin{equation}\label{eq:partition}
 \sum_\ell r_\ell=1\quad\Longrightarrow\quad
 \sum_\ell h(r_\ell)\le F.
\end{equation}
By \eqref{eq:h}, \(h\) is convex on \([0,\rho]\) and concave on
\([\rho,1]\). If two shares lie in \((0,\rho)\) and sum to \(z\),
the function \(h(t)+h(z-t)\) is convex on
\[
 [\max\{0,z-\rho\},\min\{\rho,z\}].
\]
Replacing the two shares by a pair corresponding to a maximizing
endpoint weakly increases the sum of \(h\) and removes at least one
share from \((0,\rho)\). Iterating and discarding zeros leaves at most
one share in \((0,\rho)\). Since \(\rho<1\), some share belongs to
\([\rho,1]\).

Let \(k\ge1\) count the shares in \([\rho,1]\) and let \(s\) be
the remaining share, with \(s=0\) if there is none. Concavity on the
upper interval bounds the sum by
\[
 H(s)=h(s)+k h\left(\frac{1-s}{k}\right),
 \qquad 0\le s\le \min\{\rho,1-k\rho\}.
\]
In the interior of this interval,
\[
 H'(s)=\frac{1/(4F)-Fc^2 k^2}{(1-s)^2}.
\]
Thus the sign is independent of \(s\). If \(2ak\ge1\), a maximum
occurs at \(s=0\), including the cases of a constant function or a
singleton interval. If \(2ak<1\), then \((k+1)\rho<1\), so the
right endpoint is \(\rho\) and maximizes \(H\). At that endpoint all
\(k+1\) shares belong to the concave interval, giving
\(H(\rho)\le(k+1)h(1/(k+1))\).
In either case it suffices to bound the sum for \(b\) equal shares
with \(1/b\ge\rho\). For such shares,
\[
 b h(1/b)=bc-Fb(b-1)c^2\le F,
\]
where the inequality is equivalent to \(F\ge F_b(c)\).
This proves \eqref{eq:partition}.

Finally, set \(x=\sqrt n\,u_{i(g)}\). By \eqref{eq:transfer} when
\(r_g<1\) and by the cap when \(r_g=1\),
\[
 \pos{1-F\sqrt n\,u_{i(g)}}w_g\le \frac{h(r_g)}{\sqrt n}.
\]
Sum over \(E\), drop the positive part on the left, and extend the
nonnegative sum on the right to all goods. Applying
\eqref{eq:partition} separately to the \(n\) bundles gives
\[
 W(E)-F\sqrt n\sum_i u_iW_i(E)
 \le \frac{1}{\sqrt n}\sum_j\sum_{g\in A_j}h(r_g)
 \le F\sqrt n.
\]
\end{proof}

\subsection{A unit of welfare from bundle exchanges}

The immediate bound \(\sum_i u_iW_i(E)\le S\) in
Lemma~\ref{lem:shares} gives \(F\sqrt n(1+S)\) in place of
the desired \(F\sqrt n S\).
We will select a set \(E\) that captures almost all of the relevant
welfare and bound the weighted term by \(S-1\) up to a small error.

For arbitrary weights \(d_i>0\), put \(q_i=d_i u_i\). Draw a
directed edge \(i\to j\) if
\begin{equation}\label{eq:edge}
 \frac{v_i(A_j)}{u_i}>\frac{q_j}{q_i}.
\end{equation}
There are no loops. A directed cycle would allow each member of the
cycle to take the successor's bundle, multiplying the Nash product by
more than the product of the right-hand sides, which telescopes to
one. Thus the graph is acyclic. Every vertex can reach a sink,
possibly itself. At a sink \(s\), the absence of outgoing edges gives
\begin{equation}\label{eq:sink}
 v_s(A_j)\le\frac{q_j}{d_s}\quad(j\in N),\qquad
 d_s\le\sum_j q_j,
\end{equation}
where the second inequality follows by summing and using
\(v_s(M)=1\). With all \(d_i=1\), this recovers the welfare bound
\(S\ge1\) of \citet{bei2021}. We need a sink whose weight is one
even after reducing some agents' weights.

Take \(n\) sufficiently large that \(\tau=n^{-1/8}<1/16\). Define
\begin{align}
 D&=\{j\in N:u_j\le\tau^2/\sqrt n\},\nonumber\\
 E&=\{g\in M:j(g)\in D,\ w_g\ge\tau r_g/\sqrt n\}.
 \label{eq:sets}
\end{align}
Hence \(E\) consists of goods held by agents of very low utility
whose highest values are large enough relative to their shares.
Write \(W_i=W_i(E)\) for the remainder of the upper bound and put
\[
 T=\{i\in N\setminus D:W_i\ge\tau\}.
\]
The following bound controls the utilities of agents who would
receive substantial value from \(E\) in the utilitarian allocation.

\begin{lemma}\label{lem:exchange}
With \(D,E,T\) as above,
\begin{equation}\label{eq:reserve}
 \sum_{i\in T}u_i\le S-1+16\tau S.
\end{equation}
\end{lemma}

\begin{proof}
Set \(d_i=16\tau\) on \(T\) and \(d_i=1\) elsewhere. We show that
the graph in \eqref{eq:edge} has a sink outside \(T\). This is
immediate if \(T\) is empty. Otherwise \(E\) and hence \(D\) are
nonempty. Start at any vertex in \(D\) and follow a directed path
to a sink \(s\). Suppose \(s\in T\), and consider the suffix
\[
 j_0\to j_1\to\cdots\to j_\ell=s
\]
beginning at the last vertex of \(D\) on the path. Since \(D\) and
\(T\) are disjoint, \(\ell\ge1\). All vertices of the suffix are
distinct, and only \(j_0\) belongs to \(D\).

For every \(j\in D\), \eqref{eq:sink} gives
\begin{equation}\label{eq:smallbundle}
 v_s(A_j)\le\frac{u_j}{16\tau}\le\frac{\tau}{16\sqrt n}.
\end{equation}
Consider the goods
\(C=\{g\in E:i(g)=s\}\setminus A_{j_0}\).
By our choice of the suffix, every owner of a good in \(C\) lies
outside it. Since \(W_s\ge\tau\), \eqref{eq:smallbundle} implies
\(v_s(C)\ge\tau-\tau/(16\sqrt n)\). For each \(g\in C\),
\[
 \frac{\tau r_g}{\sqrt n}\le w_g=v_s(g)
 \le v_s(A_{j(g)})\le\frac{\tau}{16\sqrt n}.
\]
Consequently each such share is at most \(1/16\).

We can choose \(B\subseteq C\) satisfying
\begin{equation}\label{eq:B}
 \sum_{g\in B}r_g\le\frac12,\qquad
 v_s(B)\ge\frac{\tau}{4\sqrt n}.
\end{equation}
If the shares in \(C\) sum to less than \(1/4\), take all of \(C\)
and use the bound on \(v_s(C)\). Otherwise add goods in any order
until the sum first reaches \(1/4\). It is then at most \(1/4+1/16\),
and the value bound follows by summing the defining inequality for
\(E\).

For \(0\le h<\ell\), give \(A_{j_{h+1}}\) to \(j_h\), and let
\(j_0\) also keep \(A_{j_0}\). Give \(B\) to \(s\).
Each agent outside the suffix retains the original bundle less any
goods in \(B\). This defines a partition because all goods in \(B\)
come from outside the suffix. Let \(L=\{j_0,\ldots,j_\ell\}\).
Each \(j\notin L\) loses a fraction
\(R_j=\sum_{g\in A_j\cap B}r_g\) of utility. By induction on the
number of factors, using \(R_j\in[0,1]\),
\[
 \prod_{j\notin L}(1-R_j)\ge1-\sum_{j\notin L}R_j
 =1-\sum_{g\in B}r_g\ge\frac12.
\]
This bound depends only on the sum of the shares transferred.
Multiplying \eqref{eq:edge} along the suffix and applying
\eqref{eq:B}, we find that the ratio of the new Nash product to
the old one is strictly greater than
\[
 \frac12\frac{q_s}{q_{j_0}}\frac{v_s(B)}{u_s}
 =\frac{16\tau\, v_s(B)}{2u_{j_0}}
 \ge\frac{16\tau}{2}\frac{\tau/(4\sqrt n)}{\tau^2/\sqrt n}
 =2.
\]
This contradicts optimality. The sink therefore lies outside \(T\).
Since its weight is one, \eqref{eq:sink} now gives
\[
 1\le\sum_i q_i
 =S-\sum_{i\in T}u_i+16\tau\sum_{i\in T}u_i.
\]
Using \(\sum_{i\in T}u_i\le S\) in the last term proves
\eqref{eq:reserve}.
\end{proof}

\subsection{Combining the bounds}

We first estimate the contribution of goods outside \(E\). Among
goods owned by agents in \(D\), those failing the value test in
\eqref{eq:sets} contribute at most \(\tau |D|/\sqrt n\le\tau\sqrt n\)
to \(W\), since the shares sum to one per owner.

For goods owned outside \(D\), separate the highest valuers according
to their utilities. At most \(\tau\sqrt n S\) agents have
\(u_i>1/(\tau\sqrt n)\), and each is credited with value at most
one across all goods. For the other highest valuers, consider one
bundle \(A_j\) with \(j\notin D\). At most one good has share greater
than \(1/2\), and it contributes at most \(c/\sqrt n\). For any
remaining good credited to one of these valuers,
\eqref{eq:transfer} gives \(w_g\le 2r_g/(\tau\sqrt n)\).
Their total contribution per bundle, including the possible large
share, is at most \((c+2/\tau)/\sqrt n\). There are at most
\(S\sqrt n/\tau^2\) bundles outside \(D\). Their contribution from
these valuers is therefore at most
\[
 \frac{S(c+2/\tau)}{\tau^2}
 \le\frac{(c+2)S}{\tau^3}=(c+2)\tau\sqrt n S,
\]
where \(\tau^4\sqrt n=1\). Adding the three estimates and using
\(S\ge1\) yields
\begin{equation}\label{eq:omitted}
 W-W(E)\le(4+c)\tau\sqrt n S.
\end{equation}

In the weighted sum of Lemma~\ref{lem:shares}, use \(W_i\le1\)
on \(T\), \(W_i<\tau\) outside \(D\cup T\), and the bound on \(u_i\)
on \(D\). Lemma~\ref{lem:exchange} gives
\begin{align*}
 \sum_i u_iW_i
 &\le \sum_{i\in T}u_i+\tau S+
             \frac{\tau^2}{\sqrt n}\sum_{i\in D}W_i\\
 &\le S-1+17\tau S+\frac{\tau^2}{\sqrt n}W.
\end{align*}
Substituting into \eqref{eq:weighted} and adding \eqref{eq:omitted},
we obtain
\begin{equation}\label{eq:uniform}
 (1-F\tau^2)W
 \le \bigl(F+(17F+4+c)\tau\bigr)\sqrt n S.
\end{equation}
For fixed \(c\), the left coefficient tends to one and is eventually
positive. The estimate holds for every Nash maximizer and is uniform
over all finite sets of goods. Dividing by \(\sqrt n S\), taking the
supremum, and then taking the limit superior gives
\[
 \limsup_{n\to\infty}\frac{P_n(c)}{\sqrt n}\le F(c).
\]

\section{Matching instances}\label{sec:lower}

Fix an integer \(b\ge1\). The construction gives most agents \(b\)
personal goods of equal, very small value. Each personal good is
worth much more to a specialist. For \(b\ge2\), a specialist who
values such a good at \(d\) and initially receives utility \((b-1)d\)
would gain a factor \(b/(b-1)\) from acquiring it. This exactly
offsets the personal owner's loss of a factor \((b-1)/b\).
We give each specialist slightly more initial utility to rule out
ties from these transfers. A separate set of common goods lets us
normalize valuations without providing a substitute for the personal
goods at any allocation with positive product.

\subsection{Goods and valuations}

For all sufficiently large \(n\), set
\[
 k=\left\lceil\frac{\sqrt n}{c}\right\rceil,\quad
 d=\frac1k,\quad m=\left\lceil\frac{bn}{k-b}\right\rceil,\quad
 p=n-k-m,\quad \eta=n^{-2}.
\]
Then \(k>b\), \(0<\eta\le d\le c/\sqrt n\), and \(b\eta\le1\).
Moreover,
\begin{equation}\label{eq:round}
 \frac{k}{\sqrt n}\longrightarrow\frac1c,\qquad
 \frac{m}{\sqrt n}\longrightarrow bc,\qquad
 \frac pn\longrightarrow1,
\end{equation}
so \(p>0\). Introduce \(k\) common goods and the following three
classes of agents. All values left unspecified are zero.

\begin{enumerate}
\item Each of \(k\) agents values each common good at \(d\) and
values only the common goods.

\item Each of \(p\) agents has \(b\) personal goods, worth \(\eta\)
each to that agent. All \(bp\) personal goods are distinct. Each of
these agents values each common good at \((1-b\eta)/k\).

\item There are \(m\) specialists. Partition the personal goods into
\(m\) groups of size at most \(k-b\), allowing empty groups. This is
possible since \(m(k-b)\ge bn\ge bp\). Assign each group to a different
specialist, who values each good in that group at \(d\).
Introduce \(b-1\) exclusive goods worth \(d\) each and one more
exclusive good worth \(\eta\) for each specialist. Only that specialist
values these goods. Write
\[
 e=(b-1)d+\eta
\]
for their combined value. A specialist with a group of size \(h\)
values each common good at \((1-e-hd)/k\).
\end{enumerate}

As \(e\le bd\) and \(h\le k-b\), we have \(e+hd\le kd=1\).
Thus all common-good values lie in \([0,d]\). Every valuation sums
to one, and every good satisfies the cap.

\subsection{Nash optimality and welfare}

Consider the allocation \(A\) in which the first class receives one
common good apiece, the second class keeps its personal goods, and
the specialists receive their exclusive goods. The three utility
levels are \(d,b\eta,e\), all positive. In any allocation with
positive product the \(k\) agents of the first class must exhaust the
\(k\) common goods, one per agent. Their utilities are fixed.

If \(b=1\), every second-class agent then needs its sole personal
good to attain positive utility. Each specialist can obtain at most
\(e=\eta\). Hence \(A\) maximizes the Nash product, and every
maximizer has the same utility vector.

Suppose \(b\ge2\) and consider an arbitrary allocation with positive
product. For a second-class agent \(j\), let \(t_j\) count the
personal goods of \(j\) that have changed hands. The factor by which
this agent's utility changes relative to \(A\) is
\[
 1-\frac{t_j}{b}\le\left(1-\frac1b\right)^{t_j}.
\]
For a specialist \(i\), let \(z_i\) count the goods from its assigned
group that it receives. Its utility factor is at most
\[
 1+\frac{z_i d}{e}\le\left(1+\frac{d}{e}\right)^{z_i}.
\]
Both power bounds follow from Bernoulli's inequality. Each grouped
good obtained by its specialist must have left its personal owner.
Writing \(t=\sum_j t_j\) and \(z=\sum_i z_i\), we have \(z\le t\).
Since \(e>(b-1)d\), the product ratio is bounded by
\[
 \left(\frac{b-1}{b}\right)^t
 \left(1+\frac{d}{e}\right)^z
 \le\left[\frac{b-1}{b}\left(1+\frac{d}{e}\right)\right]^t
 \le 1,
\]
with strict inequality for \(t>0\). When \(t=0\), a specialist
losing any exclusive good would be strictly worse off with no gain
to anyone else. Thus \(A\) is a Nash maximizer and all maximizers
have the same utilities for every \(b\).

By \eqref{eq:round} and \(\sqrt n\,d\to c\), their total utility is
\[
 S(A)=1+bp\eta+me\longrightarrow 1+b(b-1)c^2.
\]
The common goods contribute one to optimal total utility, each
personal good contributes \(d\) at its specialist, and the exclusive
goods contribute \(me\). Consequently
\[
 W=1+bpd+me,\qquad \frac{W}{\sqrt n}\longrightarrow bc.
\]
It follows that
\[
 \liminf_{n\to\infty}\frac{P_n^{+}(c)}{\sqrt n}
 \ge \lim_{n\to\infty}\frac{W}{\sqrt n\, S(A)}
 =\frac{bc}{1+b(b-1)c^2}.
\]
Choosing an index that maximizes \(F_b(c)\) and applying
\eqref{eq:uniform} proves Theorem~\ref{thm:main}.

\section{Caps above and below the transition scale}\label{sec:scales}

Consider a sequence of singleton caps \(\delta_n\in(0,1]\) and
write \(a_n=\sqrt n\,\delta_n\), so the strong price at cap
\(\delta_n\) is \(P_n(a_n)\). The two limiting regimes clarify the
role of the scale in Theorem~\ref{thm:main}.

\begin{proposition}\label{prop:scales}
If \(a_n\to0\), then \(P_n(a_n)\sim\sqrt n/2\).
If \(a_n\to\infty\), then \(P_n(a_n)\sim n\delta_n\).
Both equivalents hold for \(P_n^{+}(a_n)\) as well.
\end{proposition}

\begin{proof}
Suppose first that \(a_n\to0\). As \(c\downarrow0\), a maximizing
index \(b\) in Theorem~\ref{thm:main} tends to infinity and satisfies
\[
 \sqrt{\frac b{b+1}}\le bc\le\sqrt{\frac b{b-1}}
 \qquad(b\ge2).
\]
Thus \(bc\to1\) and \(F(c)\to1/2\). For any fixed \(c>0\),
monotonicity in the cap gives \(P_n(a_n)\le P_n(c)\) eventually.
Taking the limit superior after division by \(\sqrt n\) and then
letting \(c\downarrow0\) gives the upper bound.

For the lower bound, take \(k=\lfloor\sqrt n\rfloor\) groups of
\(L\) goods each, where \(L\) is a multiple of \(n\) large enough
that \(1/L\le\delta_n\). Each of \(k\) specialists values the goods
in a distinct group at \(1/L\) each and all other goods at zero.
Each of the remaining \(n-k\) agents values every good at \(1/(kL)\).
For any allocation, divide each specialist's utility by \(k\) and
leave the other utilities unchanged. The resulting utilities sum to
at most one, since each good contributes at most \(1/(kL)\).
By the arithmetic--geometric mean inequality their product is at most
\(n^{-n}\), with equality only if they all equal \(1/n\).
This bound is attained by giving each specialist a fraction \(k/n\)
of its own group and each remaining agent a fraction \(1/n\) of
every group. These fractions represent integer numbers of goods.
Rescaling utilities multiplies the product by a fixed factor, so all
Nash maximizers have total utility \(k^2/n+(n-k)/n\). The utilitarian
optimum is \(k\), giving the desired ratio asymptotic to \(\sqrt n/2\).

Now suppose \(a_n\to\infty\). Use the notation of
Section~\ref{sec:upper} at cap \(\delta_n\). At most \(n\) goods
have \(r_g>1/2\), contributing at most \(n\delta_n\). Among the
other goods, those credited to agents with \(u_i>1/\sqrt n\)
contribute at most \(\sqrt n S\) by normalization. For the rest,
\eqref{eq:transfer} gives \(w_g\le2r_g/\sqrt n\), so their total is
at most \(2\sqrt n\). Since \(S\ge1\),
\[
 \frac WS\le n\delta_n+3\sqrt n\sim n\delta_n.
\]

For a matching example, adapt the chain construction of
\citet{bei2021}. Set \(k=\lceil 1/\delta_n\rceil=o(\sqrt n)\).
As in Section~\ref{sec:lower}, take \(k\) common goods and \(k\)
agents who value only these goods at \(1/k\) each. Index the other
\(p=n-k\) agents by \(1,\ldots,p\) and introduce goods
\(g_1,\ldots,g_p\). Agent \(j\) values \(g_j\) at \(\eta=n^{-2}\)
and, if \(j>1\), values \(g_{j-1}\) at \((1-\eta)\delta_n\).
Each distributes the remaining value equally over the common goods.
All other values are zero. The residual value is nonnegative, and
the cap holds for all sufficiently large \(n\).
In a positive-product allocation the common goods are exhausted by
the first \(k\) agents. Agent \(1\) must then receive \(g_1\), forcing
agent \(2\) to receive \(g_2\), and so on. This assignment is feasible
and has total utility \(1+p\eta\). Giving \(g_j\) to agent \(j+1\)
for \(j<p\) yields at least \((p-1)(1-\eta)\delta_n\) in total
utility. The ratio of this last quantity to \(1+p\eta\) is asymptotic
to \(n\delta_n\).
\end{proof}

\section{Discussion}

The coefficient in Theorem~\ref{thm:main} reflects two effects of
increasing \(b\) by one. In the matching instances, each additional
personal good per owner adds \(c\) to the limiting utilitarian
optimum measured in units of \(\sqrt n\). At the Nash optimum, more
specialists are needed to value those goods, and each requires more
utility to prevent a profitable transfer. Together these changes add
\(2bc^2\) to limiting total utility at the Nash optimum. The ratio
rises precisely when \(b(b+1)c^2<1\). The bound on arbitrary shares
in Lemma~\ref{lem:shares} shows why allowing unequal values within
bundles cannot improve this trade-off.

The number of goods matters differently in the two directions of the
proof. For fixed \(c\) and \(b\), the construction uses
\(k+bp+bm=bn-(b-1)k\) goods, whereas the upper bound allows
any finite number. Thus if \(b\) is the smallest maximizing index,
even a restriction to at most \(bn\) goods leaves the limit unchanged.
What is the sharp coefficient with at most \(\lfloor\lambda n\rfloor\)
goods for fixed \(1\le\lambda<b\)? In this range the construction
cannot give \(b\) personal goods to almost every agent. The distribution
of bundle sizes across agents then becomes relevant to the bound.

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}